\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\allowdisplaybreaks[2]
\newcommand{\proofloc}[2]{\hyperref[#1]{#2, p.~\pageref*{#1}}}
\newcommand{\place}[1]{\phantomsection\label{#1}}
\newcommand{\currentheading}{}
\newtheorem*{statement}{\currentheading}
\newcommand{\startresult}[1]{\renewcommand{\currentheading}{#1}\begin{statement}}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcommand{\smallheading}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\itemline}[1]{\par\smallskip\noindent\hangindent=1.7em\hangafter=1\makebox[1.7em][l]{#1}\ignorespaces}
\newcommand{\entry}[3]{\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\if\relax\detokenize{#2}\relax\else\hyperref[#1]{#2}\fi}\hyperref[#1]{#3}\nobreak\leaders\hbox to .65em{\hss.\hss}\hfill\nobreak\hspace{.4em}\pageref{#1}\par}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Sharp convex order for Gaussian flag polynomials and moment inequalities for coherent states},pdfsubject={Young diagram, flag variety, nested minors, Gaussian polynomial, convex order}}
\title[Gaussian and compact flags]{Sharp convex order for Gaussian flag polynomials and moment inequalities for coherent states}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{27 December 2026}
\begin{document}
\begin{abstract}
For every Young diagram we identify the most concentrated normalized powers of a Gaussian flag polynomial. Among linear images of tensor products of exterior powers of initial columns, the extremizer is the product of the corresponding nested principal minors of one complex Gaussian matrix. The comparison holds for every convex test and every nonzero exponent \(s>-1/D\), where \(D\) is the largest multiplicity of a column height. The inverse endpoint is sharp.

For every compact connected semisimple group we prove sharp joint moment and power-mean comparisons on a common flag. For products of the adjoint representation of $SU(3)$ and symmetric powers of the defining representations of $SU(n)$ or their duals, coherent projectors maximize every convex test of the normalized powers of the symbol. This includes mixed and entangled states and all exponents in the open integrability range. For every highest weight we compute the coherent small-value asymptotic, including its logarithmic factor. The leading probability ratio is strictly below one for every fixed noncoherent state. A corresponding result holds for Gaussian flag polynomials.
\end{abstract}
\maketitle
\advance\abovedisplayskip by -1pt
\advance\belowdisplayskip by -1pt
\section*{Introduction}\label{opening}
Consider the cubic polynomials spanned by \(Z_{i1}(Z_{k1}Z_{\ell2}-Z_{k2}Z_{\ell1})\) in a standard complex Gaussian matrix. The linear factor and the determinant share a column. The extremizer for the normalized squared modulus is \(Z_{11}(Z_{11}Z_{22}-Z_{21}Z_{12})\). The repeated variable in this example is essential.

Triangular factorization separates the flag of column spans from independent lengths. One family of exponential variables indexed by the positive roots realizes all the angular benchmarks. Weighted homogenization controls how a polynomial responds to changes of scale. At the inverse endpoint a pole determines both the power and the logarithmic correction in the small-value probability.
\Needspace{8\baselineskip}\section*{Contents}
{\small\setlength{\parindent}{0pt}
\enlargethispage{3pt}
\entry{partI}{I}{\textsc{Coherent symbols and joint moments}}
\entry{b2}{I.1}{The joint distribution of coherent overlaps}
\entry{b3}{I.2}{The comparisons}
\entry{b4}{I.3}{A bound for the response of a random flag}
\entry{b5}{I.4}{The operator and its boundary}
\entry{b6}{I.5}{Proofs of the moment comparisons}
\entry{b7}{I.6}{Proof of the radial convex order}
\entry{b8}{I.7}{Zeros, endpoints and rigidity}
\entry{b9}{I.8}{The defining and dual representations}
\entry{b10}{I.9}{Convex order for adjoint and symmetric factors}
\entry{partII}{II}{\textsc{Gaussian polynomials and nested minors}}
\entry{b13}{II.1}{The Gaussian comparison}
\entry{b14}{II.2}{Weighted homogenization and stochastic order}
\entry{b15}{II.3}{The full matrix response at a level}
\entry{b16}{II.4}{The benchmark and the common differential equation}
\entry{b17}{II.5}{Extremization over polynomials}
\entry{b18}{II.6}{Extension to arbitrary real weights and nonlinear flag observables}
\entry{b19}{II.7}{Joint laws for different diagrams}
\entry{b20}{II.8}{A consequence for general polynomials}
\newpage\entry{partIII}{III}{\textsc{Sharp probabilities of small values}}
\entry{b22}{III.1}{An extremum for the original measurement}
\entry{b23}{III.2}{Why the constant is determined}
\entry{b24}{III.3}{The geometric input at the zero set}
\entry{b25}{III.4}{Gaussian matrices}
\entry{b26}{III.5}{Two examples at the inverse endpoint}
\entry{question}{}{Open question}
\entry{references}{}{References}}
\Needspace{12\baselineskip}
\section*{Table of results}
\begingroup\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.17}
\noindent\begin{tabularx}{\linewidth}{@{}L{.238\linewidth}>{\raggedright\arraybackslash}X L{.216\linewidth}@{}}
\toprule
Hypotheses & Conclusion & Statement and proof\\ \midrule
Any Young diagram & Nested minors maximize normalized power integrals against every convex test. & \hyperref[Gaussian-f25]{II, Theorem}\newline\proofloc{Gaussian-f122}{Proof}\\
Any highest weight, fixed state & The leading small-value probability ratio is at most \(\exp(-\delta(Y)/D)\), strictly below one outside the coherent orbit. & \hyperref[Sharp27]{III, Theorem}\newline\proofloc{Sharp56}{Proof}\\
Several symbols on a common flag & Aligned coherent symbols give sharp mixed moment bounds. & \hyperref[Joint-We42]{I, Theorem 1}\newline\proofloc{Joint-We211}{Proof}\\
One symbol, admissible powers & The coherent state maximizes ratios of power means. & \hyperref[Joint-We54]{I, Theorem 2}\newline\proofloc{Joint-We211}{Proof}\\
Independent beta or gamma radius & Normalized powers compare in convex order after radial multiplication. & \hyperref[Joint-We70]{I, Theorem 3}\newline\proofloc{Joint-We232}{Proof}\\
$SU(3)$ adjoint and symmetric factors & Convex order holds for all normalized powers in the open range, including entangled states, without an extra radius. & \hyperref[Joint-We280]{I, Theorem 4}\newline\proofloc{Joint-We291}{Proof}\\
General homogeneous polynomials & The conditional mean of the scaling derivatives belongs to the Newton polytope. & \hyperref[Gaussian-f202]{II, Section 8}\newline\proofloc{Gaussian-f208}{Proof}\\
\bottomrule
\end{tabularx}\par\endgroup
\smallskip\noindent{\small Section and equation numbers without a part designation refer to the current part.}\par

\Needspace{10\baselineskip}\section*{Part I. Coherent symbols and joint moments}\label{partI}
\Needspace{6\baselineskip}
\section*{\texorpdfstring{I.1.\enspace The joint distribution of coherent overlaps}{I.1. The joint distribution of coherent overlaps}}\label{b2}

Let \(K\) be compact, connected and semisimple. Pass to the simply connected cover, which does not change the laws. Write \(G\) for its complexification and \(X=G/B=K/T\) for the complete flag with invariant probability \(\mu\). The positive roots are chosen so that \(B\) fixes the highest lines. Use any invariant Euclidean structure on \(i\mathfrak k\), also for its dual. Write \(\omega_j\) for the fundamental weights, \(\alpha_j\) for the simple roots, and \(\rho=\sum_j\omega_j\) for the half sum of positive roots.

For an integral dominant weight \(\lambda=\sum d_j\omega_j\), let \(v_\lambda\) be a unit highest vector in \(V_\lambda\). Write \(v_\lambda(x)\) for any choice of unit representative of the corresponding line over \(x\). Here a quantum observable means the coherent-state symbol of a density matrix \(\sigma\),
\[
Y(x)=Q_\sigma(x)=\langle v_\lambda(x),\sigma v_\lambda(x)\rangle .
\]
In particular no purity is required. The benchmark is \(B_\lambda(x)=|\langle v_\lambda,v_\lambda(x)\rangle|^2\). Several weights are observed at the \emph{same} flag, and the benchmark highest lines are aligned.

The same argument applies to a larger class. Put \(L_j^*=\mathbb C v_{\omega_j}(x)\) fiberwise, with \(L_j\) the positive-sign dual equipped with its invariant metric. Let \(\theta_j=\partial\bar\partial\log\|e_j(x)\|^2\) in any local holomorphic frame \(e_j\) of the tautological line \(L_j^*\), suppressing the common \(i\) in positivity statements. These forms are semipositive. Allow \(d_j\ge0\) real and a continuous nonzero \(Y\ge0\) with
\[
\partial\bar\partial\log Y+\theta_\lambda\ge0,\qquad
\theta_\lambda=\sum_j d_j\theta_j.                 \tag{1}
\]
Equivalently, \(\log Y+\sum_jd_j\log\|e_j\|^2\) is plurisubharmonic, allowing zeros. The quantum case follows by taking the logarithm of a squared holomorphic norm, using the tensor product of highest lines. For real weights set \(B_\lambda=\prod_j B_{\omega_j}^{d_j}\).

For a real weight \(\beta=\sum b_j\omega_j\) define
\[
c_\alpha(\beta)=\frac{\langle\beta,\alpha^\vee\rangle}
{\langle\rho,\alpha^\vee\rangle},
\qquad
C(\beta)=\prod_{\alpha>0}(1+c_\alpha(\beta))^{-1}
\quad (b_j>-1\text{ for all }j).                       \tag{2}
\]
There is one joint law for \emph{all} the benchmarks. With independent mean-one exponential variables \(T_\alpha\),
\[
(-\log B_\lambda)_\lambda
\ \overset{\rm law}=\
\left(\sum_{\alpha>0} c_\alpha(\lambda) T_\alpha\right)_\lambda .
\tag{3}
\]
Indeed the joint nonnegative integer moments of the fundamental overlaps are \(1/\dim V_{\sum k_j\omega_j}\) by the tensor product of highest vectors and Schur orthogonality. By the Weyl dimension formula, Proposition 28.1~\cite{ref1}, these are the joint moments given by (3). Moments on the compact cube determine the law. This proves (3), including
\(\mathbb E\prod_j B_{\omega_j}^{b_j}=C(\beta)\) precisely in the range in (2). For the range use that each \(c_\alpha\) is a convex combination of the simple-root coordinates and that the simple roots themselves occur.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{I.2.\enspace The comparisons}{I.2. The comparisons}}\label{b3}

\par\Needspace{6\baselineskip}\place{Joint-We42}
\par\Needspace{5\baselineskip}\startresult{Theorem 1. Joint extremum}
Take finitely many \(Y_i\) of weights \(\lambda_i\) as in (1) and real exponents \(p_i\). Put \(\beta_i=p_i\lambda_i\), \(\beta=\sum_i\beta_i\). Assume the coordinates of each \(\beta_i\) and of \(\beta\) are strictly greater than \(-1\).
\end{statement}

\itemline{\(\bullet\)}
If all exponents have the same sign, then
\[
\mathord{\displaystyle
\frac{\mathbb E\prod_i Y_i^{p_i}}{\prod_i\mathbb E Y_i^{p_i}}
\ \le\ \frac{C(\beta)}{\prod_i C(\beta_i)} .}                \tag{4}
\]
\itemline{\(\bullet\)}
For two observations of opposite signs the inequality reverses.

All moments displayed are finite. Equality is attained by simultaneous coherent overlaps at any common flag, allowing individual positive multiples. In the opposite-sign case these aligned observables \emph{minimize} the mixed ratio. The theorem includes different representations and different, potentially incompatible, states.

\par\Needspace{6\baselineskip}\place{Joint-We54}
\par\Needspace{5\baselineskip}\startresult{Theorem 2. Sharp comparison of power means}
For a single weight with \(D=\max_j d_j>0\) and any
\(-1/D<p<q<\infty\), including either exponent zero,
\[
\mathord{\displaystyle
\frac{(\mathbb E Y^q)^{1/q}}{(\mathbb E Y^p)^{1/p}}
\ \le\
\frac{ C(q\lambda)^{1/q}}{ C(p\lambda)^{1/p}} .}              \tag{5}
\]
At zero use the geometric mean. The lower endpoint is sharp already on the benchmark. A further consequence is
\[
\operatorname{Var}(\log Y)\le\sum_{\alpha>0}c_\alpha(\lambda)^2,\qquad
\operatorname{Cov}(\log Y_1,\log Y_2)
\le\sum_{\alpha>0}c_\alpha(\lambda_1)c_\alpha(\lambda_2). \tag{6}
\]
For unit-trace quantum states equality in (5) for distinct exponents forces a coherent projector.
\end{statement}

\par\Needspace{6\baselineskip}\place{Joint-We70}
\par\Needspace{5\baselineskip}\startresult{Theorem 3. Convex order on the radial cone}
Take \(0<a\le 2/D\). Let \(R\) be independent with density \(ar^{a-1}\) on \((0,1)\), or with the unit-rate Gamma density of shape \(a\). For every \(-1/D<s<\infty,\ s\ne0\),
\[
\mathord{\displaystyle
\frac{(R Y)^s}{\mathbb E(R Y)^s}
\le_{\rm cx}
\frac{(R B_\lambda)^s}{\mathbb E(R B_\lambda)^s} .}       \tag{7}
\]
For this statement require also \(a+s>0\). Centered logarithms compare in convex order as well. For a full flag and the anticanonical weight \(\lambda=2\rho\) one can take \(a=1\), i.e. the uniform or exponential law. In the quantum case with \(s=1\) the means are already equal.
\end{statement}

The extra radial factor in (7) is independent on each side. Equations (4)--(6) concern the original flag. Section 9 treats the adjoint representation of \(SU(3)\) directly, and Part III concerns the probabilities of small values on the original flag.

\smallheading{Comparison with prior work.}
Zhang, Theorem 1.2 and Corollary 1.3~\cite{ref2} prove the sharp one-state quantum entropy and positive-power inequalities for all these groups. They include the positive-power quantum case of (5) with one exponent fixed at \(1\). Here the quantities in (4) couple unrelated representations through the same measurement. The comparison between arbitrary normalizations in (5), the inverse regime and the radial convex order in (7) need additional arguments. The proof uses classical highest-weight theory and a positivity theorem of Berndtsson. Lieb and Solovej~\cite[Theorem 2.1]{ls} proved the convex comparison at the first power for symmetric representations. The proof below treats the normalization as part of the variation. This is needed even to reduce an inverse power of a mixed state to a pure-state question.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{I.3.\enspace A bound for the response of a random flag}{I.3. A bound for the response of a random flag}}\label{b4}

First take all data smooth and positive. Define
\[
a_j(A,x)=\|A v_{\omega_j}(x)\|^2,\quad
a_\lambda=\prod_j a_j^{d_j},\qquad
Y_A(x)=a_\lambda(A,x)Y(Ax),\qquad A\in G .
\]
Here and below \(A\) acts in the indicated representation. The \(a\)'s obey the multiplicative rule for composition. For \(H\in i\mathfrak k\) use right differentiation \(A\mapsto A e^{tH/2}\), with gradient \(\nabla\) in the invariant norm. Put
\[
u=\log Y_A,\qquad W=\nabla u,\qquad
M_p=\mathbb E e^{pu},\qquad
K_p=\frac{\mathbb E e^{pu} W}{M_p}.
\]
Let \(\mathcal O_\lambda\) denote the convex hull of the compact adjoint orbit of \(\lambda\), using the invariant metric for identification. Its support function is \(h_\lambda(H)=\langle\lambda,H^+\rangle\), where \(H^+\) lies in the dominant chamber and is conjugate to \(H\). To see this, first take \(H\) regular. At a maximum on the orbit the representative commutes with \(H\), so lies in the Weyl orbit in the same Cartan subalgebra. The largest pairing is the dominant one, by reflection, and continuity treats singular \(H\). In particular
\[
\langle w,w'\rangle\le\langle\lambda,\lambda'\rangle
\quad(w\in\mathcal O_\lambda,\ w'\in\mathcal O_{\lambda'}).
\tag{8}
\]

We claim both
\[
K_p\in\mathcal O_\lambda \quad(p\ge-2/D)                         \tag{9}
\]
for the present smooth positive data, and for \(0<a\le 2/D\),
\[
\frac{\mathbb E[{\bf1}_{u>t}e^{-au}W]}
{\mathbb E[{\bf1}_{u>t}e^{-au}]}
\in\mathcal O_\lambda                                      \tag{10}
\]
at all levels with no atom and positive denominator. These are different bounds. The second one is localized in the level variable.

For positive powers the logarithm of \(M_p(Ae^{zH/2})\) is subharmonic in \(z\). Indeed \(u_z=\log Y_{Ae^{zH/2}}\) is plurisubharmonic jointly in \(z,x\) after adding a fixed local potential for \(\theta_\lambda\), by (1) and holomorphic pullback. Integration of \(e^{pu_z}\) preserves logarithmic subharmonicity by Hölder. The integral is independent of \(\operatorname{Im}z\) by compact invariance, hence its logarithm is convex on the real axis. As \(r\to+\infty\),
\[
u_r(x)\le r h_\lambda(H)+O_A(1)                     \tag{11}
\]
uniformly, by the largest eigenvalue in each fundamental representation. Bounding the slope at zero by the slope at infinity yields (9) for \(p>0\), then for \(p=0\) by continuity.

For the other statements we use Berndtsson, Theorem 1.1~\cite{ref3}, which asserts that the negative logarithm of the integrated volume of a plurisubharmonically varying anticanonical metric is subharmonic. In this application all metrics are locally bounded. In local coordinates write \(d\mu=e^{-\phi_0}dV\). Then
\[
\partial\bar\partial\phi_0=2\sum_j\theta_j .
\]
Indeed the holomorphic tangent weights at the base flag are the negative roots, so its determinant is the homogeneous line of fiber weight \(-2\rho\), the tensor product of the \(L_j^2\). The two invariant metrics on it differ by a constant. This also verifies the positivity hypothesis on the anticanonical line.

Thus for \(0<a\le 2/D\), \(\phi_0+a u_z\) has nonnegative curvature jointly. Apply Berndtsson to get convexity of \(-\log M_{-a}(Ae^{rH/2})\). The bound (11) controls its slope from above by \(a h_\lambda(H)\). Differentiation gives (9) for \(p=-a\).

For (10) use the maximum of two plurisubharmonic metric weights,
\[
\phi_0+a\max\{0,u_z-t-(\operatorname{Re}z)h_\lambda(H)\}.
\]
The negative logarithm of its total volume is again convex in \(\operatorname{Re}z\) and now bounded above on the positive ray, by (11). Its derivative at zero is nonpositive. After canceling a common positive factor this gives
\[
\mathbb E[{\bf1}_{u>t}e^{-au}
(\langle W,H\rangle-h_\lambda(H))]\le0 .
\]
This proves (10). The case of a weight zero is constant on \(X\) and can be discarded.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{I.4.\enspace The operator and its boundary}{I.4. The operator and its boundary}}\label{b5}

Let \(\mathcal L=\sum D_H^2\) in an orthonormal basis of \(i\mathfrak k\). For real \(\beta=\sum b_j\omega_j\) write \(a_\beta=\prod a_j^{b_j}\) and put
\[
m(A)=\mathbb E\, a_\beta(A,x) f(Ax),\qquad
\ell(\beta)=\|\beta\|^2+2\langle\rho,\beta\rangle .
\]
For any continuous \(f\),
\[
\mathcal L m=\ell(\beta)m.                    \tag{12}
\]
Indeed after changing \(x\) by \(e^{tH/2}\), the differentiated measure at the identity, summed over \(H\), has a smooth invariant density by conjugation invariance, hence a constant one. The multiplicative rule transports this calculation to every \(A\). Test on the constant one at the identity. The log derivative of \(a_\lambda\) at the base flag is \(\lambda(H)\) on the Cartan and zero on root directions. The sum of its log second derivatives is \(2\langle\rho,\lambda\rangle\). To check this last equality use integral \(\lambda\) and
\[
\left.\frac{d^2}{dt^2}\right|_0
\log\langle v_\lambda,e^{t\,d\pi(H)}v_\lambda\rangle
=\langle (d\pi(H))^2\rangle-\langle d\pi(H)\rangle^2 .
\]
For each positive root use the orthonormal Hermitian combinations of dual root vectors \(E_\alpha,E_{-\alpha}\) with \(E_\alpha^*=E_{-\alpha}\). The sum of their squares in this pair is \(E_\alpha E_{-\alpha}+E_{-\alpha}E_\alpha\), with expectation \(\langle\alpha,\lambda\rangle\) by the highest-vector condition and the bracket. Cartan variances vanish. Linearity of the log applies to real \(\beta\). Adding the squared first derivative proves (12).

The same change of variables including the log shift gives, with \(c=\|\lambda\|^2,\ b=2\langle\rho,\lambda\rangle\),
\[
\mathcal L\mathbb E\varphi(u)
= c\mathbb E\varphi''(u)+b\mathbb E\varphi'(u).       \tag{13}
\]
One can also differentiate (12) in a real parameter \(p\) for \(a_{p\lambda}Y(Ax)^p\) at \(p=0\), then approximate smooth tests in \(C^2\) on compact intervals.

Here are details of the comparison at infinity. Use the Cartan decomposition \(A=k_1e^{H/2}k_2\), \(H\) dominant, and put
\[
D_\beta=e^{\langle\beta,H\rangle},\qquad
R_j=e^{-\langle\alpha_j,H\rangle}\in(0,1].
\]
In each fundamental representation
\[
B_{\omega_j}(k_2 x)
\le a_j(A,x)/D_{\omega_j}\le1 .                        \tag{14}
\]
This is expansion into weights, retaining the highest line for the lower bound. If each \(b_j>-1\) and \(f\) is strictly positive and continuous, then
\(m\asymp D_\beta\) uniformly in \(A\). For the upper bound keep only the negative exponents in (14) and use (3). For the lower bound restrict to flags with all fundamental overlaps at least \(1/2\), a set of fixed positive measure after rotation. In particular, any finite products with these total exponents have a little extra integrability after removing their scale, even when some exponents are negative.

If \(\max_j R_j\to0\), then after division by the leading singular value every fundamental action tends in operator norm to its highest-line term, with error at most \((\max_j R_j)^{1/2}\) in the moving frames. Every other weight is lower by a nonzero nonnegative integral combination of simple roots. Outside the null sets of zero overlap, \(Ax\) approaches \(k_1x_0\) in the moving coordinates \(x'=k_2x\), where \(x_0\) is the base flag. Indeed the collection of the fundamental projective lines embeds the flag, since the intersection of their stabilizers is \(B\). Thus
\[
\frac{m(A)}{D_\beta}-
f(k_1x_0)C(\beta)\ \longrightarrow\ 0              \tag{15}
\]
uniformly in both compact factors. This follows by (14), uniform continuity and dominated convergence in \(x'\). The same reasoning gives joint convergence for observables on this flag, keeping their common overlap variables in (3).

We will use the following maximum principle. Suppose \(m>0\) satisfies (12), \(m\asymp D_\beta\), \(b_j>-1\), and \(\nabla\log m\) is bounded. A smooth bounded function \(F\) satisfying
\[
\mathcal D_m F:=(\mathcal L+2\langle\nabla\log m,\nabla\rangle)F
\ge0
\]
is bounded above by its uniform limiting upper bound as \(\max R_j\to0\). For the proof use the positive barrier
\[
W_*=\sum_j\mathbb E a_{\beta-\epsilon\alpha_j}(A,x).
\]
Choose \(\epsilon>0\) small enough to keep all shifted coordinates greater than \(-1\) and \(1+b_j-\epsilon>0\). The \(j\)-th summand divided by \(m\) is comparable to \(R_j^\epsilon\), and
\[
\ell(\beta-\epsilon\alpha_j)-\ell(\beta)
=-\epsilon\|\alpha_j\|^2(1+b_j-\epsilon)<0.
\]
Thus \(\mathcal D_m(W_*/m)\le-\kappa W_*/m\) for a fixed \(\kappa>0\). If the claimed bound failed, subtract \(\delta W_*/m\) from \(F\), preserving a strict excess somewhere for small \(\delta>0\). Then subtract
\[
\eta\log\big(\operatorname{tr}\pi(A)^*\pi(A)
+\operatorname{tr}(\pi(A)^*\pi(A))^{-1}\big),
\]
using the direct sum of the fundamental representations. The logarithm is positive and proper by Cartan decomposition, and its first and second directional derivatives are bounded, by differentiating the traces against \(e^{\pm t\,d\pi(H)}\) for unit directions. At a maximum for sufficiently small \(\eta\), some \(R_j\) must be bounded below by a positive constant independent of \(\eta\), since the excess remains strictly positive. Application of \(\mathcal D_m\) there gives a lower bound \(\delta\kappa W_*/m-O(\eta)>0\), a contradiction.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{I.5.\enspace Proofs of the moment comparisons}{I.5. Proofs of the moment comparisons}}\label{b6}\label{Joint-We211}

For (4) let \(m=\mathbb E\prod_iY_{i,A}^{p_i}\) and \(N=\prod_i M_{i,p_i}\), where the latter uses separate means. Then \(m\) satisfies (12) for \(\beta\), while
\[
\frac{(\mathcal L-\ell(\beta))N}{N}
=2\sum_{i<j} p_i p_j
\big(\langle K_{i,p_i},K_{j,p_j}\rangle
-\langle\lambda_i,\lambda_j\rangle\big).   \tag{16}
\]
All brackets are nonpositive by (8)--(9). Moreover \(\nabla\log m\) is bounded. Individual right log derivatives of \(Y_{i,A}\) may lack a uniform bound in \(A\). A change of variables by the small right factor transfers the first derivative of the integral to the smooth Jacobian and \(a_\beta\) factors at the identity, with bounded log derivatives on the compact flag. The same argument applies to signed exponents of positive data.

For like signs \(-N/m\) is subharmonic for \(\mathcal D_m\), since \(\mathcal D_m(N/m)=(\mathcal L-\ell(\beta))N/m\). It is bounded by (14), and (15) gives its limit \(-\prod_i C(\beta_i)/C(\beta)\), the values of the individual functions canceling. The maximum principle proves (4). For two opposite signs apply it to \(N/m\).

For (5) define \(f_p=p^{-1}\log M_p\), with \(f_0=\mathbb E u\), and let \(J=f_q-f_p\) for \(p<q\). Then \(\nabla f_p=K_p\) and
\[
\mathcal L f_p=b+p(c-\|K_p\|^2),\qquad
\mathcal D_{M_p} J
=(q-p)(c-\|K_q\|^2)-p\|\nabla J\|^2.                        \tag{17}
\]
In particular for any \(k>\max(0,p)\), \(\mathcal D_{M_p} e^{kJ}\ge0\) by (8)--(9). The function \(J\) is bounded and its limit is the logarithm of the right side of (5), by (14)--(15). At zero exponent use the integrable logarithms from (3), (14). This proves (5).

\Needspace{6\baselineskip}
\section*{\texorpdfstring{I.6.\enspace Proof of the radial convex order}{I.6. Proof of the radial convex order}}\label{b7}\label{Joint-We232}

Use \(R\) with density \(ar^{a-1}\) first, and put \(v=u+\log R\). Conditional on \(u\), the density at \(v=t\) is
\(a e^{a(t-u)}{\bf1}_{t<u}\). Thus (10) says precisely
\[
\mathbb E[W\mid v]\in\mathcal O_\lambda
\quad\text{almost surely}.         \tag{18}
\]
Filtering by levels of \(v\) is the reason the localized estimate is needed.

Write \(M=\mathbb E e^{sv}\), \(Z=e^{sv}/M\) and \(F=\mathbb E\Phi(Z)\), with \(\Phi\) smooth convex of bounded slope and \(\Phi''\) compactly supported inside the positive axis. Then \(\nabla\log M=sK_s\), and (13) holds for \(v\) by conditioning on \(R\). For each fixed \(A\), derivatives in a neighborhood are dominated using \(a+s>0\) and compactness of \(X\). The product rule gives
\[
\begin{aligned}
\mathcal D_M F
&=s^2\mathbb E\!\left[\Phi''(Z)Z^2
(c+\|K_s\|^2-2\langle W,K_s\rangle)\right]  \\
&\ge s^2(\sqrt c-\|K_s\|)^2 \mathbb E[\Phi''(Z)Z^2]\ge0 .
\end{aligned}                                                       \tag{19}
\]
For the first line apply (13) with the denominator frozen. Its \((s^2 c+sb)\mathbb E Z\Phi'(Z)\) term cancels the derivative of \(M\) using (12). The first-derivative cross terms in \(\Phi'\) give the drift on the left, and differentiating \(Z\) within \(\Phi'\) gives the two inner-product terms on the right. For the inequality use (18) and Cauchy--Schwarz.

The function is bounded by the linear growth of \(\Phi\) and the normalization of \(Z\). Its boundary limit is the corresponding expression for \(R B_\lambda\) by (14)--(15) and a little extra integrability in both independent factors. The maximum principle and approximation of \((z-t)_+\) prove (7). Multiplication by an independent positive integrable factor of mean one preserves convex order by conditioning. Multiplying the Beta variable \(R\) by an independent unit-rate \({\rm Gamma}(a+1)\) gives a \({\rm Gamma}(a)\) variable, as follows at once by the change of variables to product and sum of independent Gamma components of shapes \(a,1\). Use the normalized \(s\)-power of that independent multiplier to prove the other assertion. The centered log case follows by subtracting 1, dividing by \(s>0\), and letting \(s\downarrow0\).

\Needspace{6\baselineskip}
\section*{\texorpdfstring{I.7.\enspace Zeros, endpoints and rigidity}{I.7. Zeros, endpoints and rigidity}}\label{b8}

Approximate each observable uniformly by smooth positive ones by convolution with a compact-group approximate identity on \(K\), followed by adding a positive constant tending to zero. The invariant curvature in (1) is preserved. In a fixed chart, apply the submean inequality and Hölder to the positive sums or integrals with a common local weight. A positive constant also satisfies (1).

Inequality (5) with \(q=1\) and \(-1/D<p<0\) gives a uniform upper bound on the \(p\)-th moments of the approximants since their means converge to a strictly positive number. By Fatou the limit is positive almost everywhere. A slightly more negative exponent gives uniform integrability and passes (5), (7), and the logarithm limits to the original data. In (4) with negative powers, one can increase the absolute values of all negative exponents by a small common factor and remain inside the strict range. Equation (4) for the approximants bounds that stronger joint moment, giving uniform integrability. With opposite signs there is only one negative power and the positive factor stays bounded. This proves the finiteness statements and the comparisons. In (6) expand the logarithm of (4) with two small equal positive exponents through second order, using (3) and the just established exponential integrability of the logarithms near zero. Taking identical inputs gives the variance statement.

For the equality assertion of Theorem 2, \(p^{-1}\log(\mathbb E Y^p/C(p\lambda))\) is real analytic across the whole open interval, including the removable point zero. By (5) it is nonincreasing. Equality for distinct arguments gives constancy throughout. For a quantum state it is zero at \(1\) by Schur orthogonality. Taking \(p\to\infty\) gives \(\max Y=1\). The unit vector at that maximizing flag therefore carries the entire trace of the positive density matrix, which is its coherent projector.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{I.8.\enspace The defining and dual representations}{I.8. The defining and dual representations}}\label{b9}

Take two systems in the defining and dual representations of \(SU(n)\), \(n\ge3\). Measure the first on a random line \(u\) and the second on the complementary covector to a random hyperplane containing \(u\). In vector coordinates write the second test on \(v\perp u\), absorbing conjugation in the state. With \(S,T\) positive of trace one, \(U=u^*S u,\ V=v^*T v\), for \(p,q>0\) the theorem gives
\[
\mathbb E U^p V^q
\le \mathbb E U^p\,\mathbb E V^q\,
\frac{(1+p/(n-1))(1+q/(n-1))}
{1+(p+q)/(n-1)} .
\]
Here the only positive root using both end nodes is the full interval. For \(p>0,\ -1<q<0\) the sign reverses. Orthogonal pure states attain both comparisons. The same formula with \(p=q=1\) gives \(1/(n^2-1)\) as the maximal joint moment, consistent with direct conditional integration. Formula (6) gives the sharp covariance bound \(1/(n-1)^2\) for the two logarithms.

For a single system in the \(SU(3)\) adjoint representation the general random variable for a pure state is \(|v^*T u|^2\), where \(T\) has trace zero and Hilbert--Schmidt norm one. The highest weight is \(\omega_1+\omega_2=\rho\). The extremal law has negative logarithm \({\rm Gamma}(3,1)\), so \(C(p\rho)=(1+p)^{-3}\) for \(p>-1\). In particular the sharp variance of the logarithm is 3. For the all-convex comparison in this example one can do better than the radial statement, as developed below.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{I.9.\enspace Convex order for adjoint and symmetric factors}{I.9. Convex order for adjoint and symmetric factors}}\label{b10}

\par\Needspace{6\baselineskip}\place{Joint-We280}
\par\Needspace{5\baselineskip}\startresult{Theorem 4}
Take any product of groups $SU(n)$ and one of the following representations on each factor.
\begin{itemize}
\item The adjoint representation for $n=3$.
\item A positive symmetric power of the defining representation or its dual for any $n\ge2$.
\end{itemize}
Write $\lambda$ for the combined highest weight and $D$ for its largest coefficient in the fundamental weight basis. For every density matrix on this tensor product, including entangled states, and $-1/D<s<\infty$, $s\ne0$,
\[
 \frac{Q_\sigma^s}{\mathbb E Q_\sigma^s}
 \le_{\rm cx}\frac{B_\lambda^s}{C(s\lambda)} .\tag{20}
\]
The centered logarithms compare as well. Equality for a strictly convex test with finite expectations forces a coherent projector. In particular for the single adjoint factor and $T\sim{\rm Gamma}(3,1)$,
\[
 Q_\sigma\le_{\rm cx}e^{-T},\qquad
 \frac{Q_\sigma^s}{\mathbb E Q_\sigma^s}\le_{\rm cx}(1+s)^3e^{-sT}
 \quad(s>-1,\ s\ne0). \tag{21}
\]
For a pure adjoint state $Q_\sigma=|v^*T_0 u|^2$ with $T_0$ traceless of Hilbert--Schmidt norm one and $u,v$ two columns of a Haar unitary.
\end{statement}

\Needspace{6\baselineskip}
\subsection*{A one-column inequality}\label{b11}\label{Joint-We291}

For a continuous \(F\ge0\) on \(\mathbb C^m\) with \(F(cz)=|c|^2F(z)\) and \(\log F\) plurisubharmonic, let \(u\) be uniform on the unit sphere. For \(H\succeq0\) and any bounded continuous increasing \(\psi\),
\[
t\longmapsto\mathbb E\psi(F(e^{tH/2}u))
\quad\text{is nondecreasing}.       \tag{A}
\]

For \(j\ge2\) set \(\phi_j(x)=x^j+x/j\), \(g_j(x)=\phi'_j(x)e^{-\phi_j(x)}\), and first take the radial density proportional to \(g_j(|z|^2)\). For a rank-one \(H=vv^*\) its derivative as a pushed-forward density at \(t=0\), omitting the positive normalizer, is
\[
-|v|^2g_j-|\langle z,v\rangle|^2g'_j
=\partial_v\bar\partial_v e^{-\phi_j(|z|^2)} .
\]
On the balanced pseudoconvex set \(\Omega=\{F<a\}\) with \(a>0\) its integral is nonpositive. In fact the weighted Hörmander estimate, Theorem 6.3~\cite{ref4} with weight \(\phi=\phi_j(|z|^2)\) and data \(\bar\partial(\partial_v\phi)\) gives
\[
\int_\Omega|\partial_v\phi|^2e^{-\phi}
\le\int_\Omega \phi_{v\bar v}e^{-\phi}.
\]
The solution \(\partial_v\phi\) is minimal since its circle degree is \(-1\) and the holomorphic weighted space on a balanced domain has only nonnegative modes. The squared dual Levi norm of the data is the displayed right integrand before weighting. All integrals are finite by radial decay. This proves the sign for upper thresholds, since the derivative integrates to zero on all space. Linearity gives every positive \(H\), and applying the result to \(F\circ e^{tH/2}\) gives the derivative at any time. The radial law converges to uniform sphere measure since \(g_j(x)\,dx\) has survival \(e^{-\phi_j(x)}\) and the squared radius has the additional density factor \(x^{m-1}\) followed by normalization. Thus (A) follows. Identically zero functions are harmless.

\smallheading{The adjoint factor.}
Take the state vector $T_0^*$ and the flag vector $uv^*$. For $g=e^{tH/2}$, $H$ Hermitian, their pairing after the flag action is $\operatorname{tr}(T_0 guv^* g^{-1})=v^*g^{-1}T_0gu$. Scalar directions act trivially, so we can test on all Hermitian matrices. Write \(q=|v^*T_0u|^2\) and let \(W\) be the log derivative matrix of \(q\) in this convention. Its trace is zero. We claim
\[
-I\preceq \mathbb E[W\mid q]\preceq I.               \tag{22}
\]
Here the claim can be read on compact positive levels only, using smooth weights supported away from zero.

Conditional on \(u\), the vector \(v\) is uniform in \(u^\perp\), so the law of \(q\) is that of \(L\|u\wedge T_0u\|^2\), with \(L\) uniform on \((0,1)\) independent of \(u\). This applies for the whole one-parameter family, and therefore also after differentiating the expectation of a smooth increasing test. For the transformed matrix the wedge equals
\[
u\wedge g^{-1}T_0g u
= (\wedge^2 g^{-1})\big((g u)\wedge T_0(g u)\big).
\]
For \(H\succeq0\) the input contribution to the derivative of the increasing test is nonnegative by the one-column inequality (A). Apply it to \(\|z\wedge T_0z\|\), homogeneous of squared degree one with plurisubharmonic logarithm, and compose the test with \(x\mapsto Lx^2\). The output contribution to the log derivative is \(-\operatorname{tr}(H P_{\operatorname{span}(u,T_0u)})\ge-\operatorname{tr}H\). For an arbitrary nonnegative smooth weight \(b\) compactly supported in \((0,\infty)\) take the test with derivative \(b(x)/x\). This proves the lower bound in (22) after integration against \(b(q)\). For the upper bound swap \(u,v\) and use \(T_0^*\), which reverses \(H\). Such test integrals differentiate under the integral sign on the compact sample space since the test is constant near zero.

In dimension three every traceless Hermitian contraction belongs to the convex hull of the orbit of \(\operatorname{diag}(1,0,-1)\), the weight \(\rho\) in trace normalization. Indeed the plane of trace zero cuts the cube \([-1,1]^3\) in the hexagon with vertices the permutations of \((1,0,-1)\). This proves the full conditional bound for this representation at every transformed pure state.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small, x=1cm,y=1cm]
\definecolor{cold}{RGB}{24,75,128}
\definecolor{fire}{RGB}{164,65,20}
\begin{scope}[scale=1.02]
\draw[thin,gray,dashed] (0,0) circle (1.82);
\filldraw[fill=cold!10,draw=cold,very thick] (0:1.82) --(60:1.82)--(120:1.82)--(180:1.82)--(240:1.82)--(300:1.82)--cycle;
\foreach \ang/\lab/\pos in {0/{1,0,-1}/right,60/{1,-1,0}/above,120/{0,-1,1}/above,180/{-1,0,1}/left,240/{-1,1,0}/below,300/{0,1,-1}/below}{
\fill[cold] (\ang:1.82) circle (1.25pt) node[\pos,black,fill=white,inner sep=1.7pt] {$\scriptstyle(\lab)$};}
\draw[->,thick,fire] (0,0) -- (.68,.62) node[above,fire] {$K_s$};
\fill (0,0) circle (1pt);
\draw[fire] (1.82,-.93) -- (1.82,-.08) (1.82,.08)--(1.82,.93);
\node at (0,-2.64) {$\sum x_i=0,\quad -1\le x_i\le1$};
\end{scope}
\begin{scope}[shift={(7.7,0)}]
\draw[thin,gray,dashed] (0,0) circle (1.82);
\filldraw[fill=cold!10,draw=cold,very thick] (90:1.82)--(210:1.82)--(330:1.82)--cycle;
\fill[cold] (90:1.82) circle (1.25pt) node[above,black] {$(d,0,0)$};
\fill[cold] (210:1.82) circle (1.25pt) node[below,black,fill=white,inner sep=1.5pt] {$(0,d,0)$};
\fill[cold] (330:1.82) circle (1.25pt) node[below,black,fill=white,inner sep=1.5pt] {$(0,0,d)$};
\draw[->,thick,fire] (0,0)--(-.36,.56) node[above left,fire] {$K_s$};
\fill (0,0) circle (1pt);
\draw[fire] (-.94,1.82)--(.94,1.82);
\node at (0,-2.64) {$\sum x_i=d,\quad x_i\ge0$};
\end{scope}
\end{tikzpicture}
\caption{The allowed mean responses in eigenvalue coordinates for the adjoint of $SU(3)$ and the $d$th symmetric power in three variables. The second diagram keeps the scalar part. Each arrow starts at the barycenter. Only a vertex attains the circumradius. At such a vertex an exposing direction selects just one weight line.}
\end{figure}

\smallheading{Symmetric factors and products.}
For a pure state on $\operatorname{Sym}^d\mathbb C^n$ the symbol on a line is $|P(u)|^2$ for a homogeneous polynomial of degree $d$. Apply (A) to $|P|^{2/d}$ with the increasing test composed with the $d$th power. The conditional log response is positive semidefinite by testing every positive direction against $b(q)$ as above. Its trace is $d$ by homogeneity. These matrices form the convex hull of the conjugates of $\operatorname{diag}(d,0,\ldots,0)$ by spectral decomposition. Subtract the scalar part for $SU(n)$. The dual case follows by the automorphism $g\mapsto(g^{-1})^{\mathsf T}$, which sends Haar measure to itself on the compact form.

Now let the state on the full tensor product be pure. In a given factor fix the other flags. Contracting against their unit representatives gives one vector in this factor. Its length has no effect on the conditional bound, since the positive level can be rescaled, and the zero vector makes no contribution to a test supported away from zero. Integrate over the fixed flags. Thus the conditional response $\eta(q)=\mathbb E[W\mid q]$ belongs to the product of the orbit hulls, which is $\mathcal O_\lambda$. This holds after every group transformation, since it still acts on a single vector.

\smallheading{Why an extremal state is pure.}
The following reduction works in every irreducible representation in Part I. Fix an admissible $s\ne0$. Put $q=Q_\sigma$, $M=\mathbb E q^s$, $Z=q^s/M$. Maximize $\mathbb E\Phi(Z)$ over density matrices for a smooth convex function with bounded slope, with $\Phi''>0$ on $(0,\infty)$ and $z^2\Phi''(z)$ bounded. Such tests approximate every $(z-t)_+$ by smoothing the corner and adding a small multiple of $\sqrt{1+z^2}$. A maximum exists by compactness and Theorem 2, using a slightly stronger inverse moment for negative $s$.

On the range of a maximizer take any real orthonormal basis $H_j$ of the Hermitian matrices in the trace inner product. Deform the state to
$\sigma^{1/2}(I+\sum t_jH_j)\sigma^{1/2}$. Normalizing its trace does not change $Z$. With $v=v_\lambda(x)$ and $w=\sigma^{1/2}v/\sqrt q$ where $q>0$, the unnormalized symbol is affine in $t$ and
\[
 \partial_j q/q=w^*H_jw,\qquad
 \sum_j(\partial_j q/q)^2=\operatorname{tr}((ww^*)^2)=1 .
\]
Thus at zero, for the ordinary Laplacian in $t$, $\Delta q^s=s(s-1)q^s$ and $\Delta M=s(s-1)M$. The quotient obeys
\[
 (\Delta+2\nabla\log M\cdot\nabla)Z=0,\qquad
 0\ge(\Delta+2\nabla\log M\cdot\nabla)\mathbb E\Phi(Z)
   =\mathbb E\Phi''(Z)|\nabla Z|^2 .
\]
The relative derivatives of $q$ are bounded and the nearby symbols are comparable to $q$, justifying differentiation by domination. Consequently $ww^*$ is constant almost surely, since each of its coordinates is $\partial_j\log M/s$. But
$\mathbb E[qww^*]=\sigma/\dim V_\lambda$ by Schur orthogonality. Hence $\sigma$ has rank one.

\smallheading{Extremization with zeros.}
We can now apply the conditional bound for a pure state. Along a group orbit the functional is twice differentiable even at zeros of the symbol. After changing the flag, the transformed numerator becomes the original power times a smooth positive multiplier, with locally bounded derivatives of its logarithm. The Jacobian has the same property. Thus the derivatives through order two are bounded under the integral by a constant times $1+q^s$. Formula (13) follows by this change of variables as before.

For detail on using a conditional log derivative near zeros, first take smooth tests with curvature compactly supported inside the positive axis, as in (19). The mixed term uses the log gradient only on compact positive levels. The conditional mean satisfies
\[
 K_s=\nabla\log M/s=\mathbb E[q^s\eta(q)]/\mathbb E q^s.
\]
Indeed take primitives of $s e^{su}\chi_k(u)$ in the log variable, with smooth compactly supported cutoffs increasing to one. Fix the primitives to vanish at $-\infty$ when $s>0$, and at $+\infty$ when $s<0$. They are bounded by $e^{su}$ and their derivatives by $|s|e^{su}$. After the flag change, differentiate and pass to the limit to obtain the identity. It follows that (19) holds without the extra radius. To pass that inequality to the maximizing test cut off $\Phi''$ on increasing compact subintervals of $(0,\infty)$, keeping the value and derivative at one. The slopes stay uniformly bounded, and the same domination after the flag change applies because $z^2\Phi''(z)$ is bounded.

At the maximum the left side of (19) is nonpositive. Since $\Phi''>0$, it follows that $\|K_s\|=\|\lambda\|$. The hull touches this sphere only along the orbit. By the variance identity and $\|\eta\|\le\|\lambda\|$, the average giving $K_s$ forces $\eta=K_s$ almost everywhere. In particular $K_1=K_s$.

Choose a regular Hermitian direction exposing that orbit point. By Schur orthogonality the first moment of the transformed pure symbol is proportional to the squared norm of the transformed vector. In a weight basis this norm is a sum of squared coefficient magnitudes times exponentials of the corresponding slopes. Its logarithmic derivative is the maximal slope. Hence only the highest line in the chosen chamber occurs, and the state is coherent. In the single adjoint case the sum is over the entries of $T_0$, with slopes $h_j-h_i$ in an eigenbasis of the direction. Precisely one entry can have the maximal slope.

This proves (20) by the approximation above, and the centered log assertion follows by a limit at zero. Equality for any strictly convex test of finite expectation implies equality in all positive-part tests by integration against the curvature measure, which charges every open interval. Thus the normalized laws agree. Undoing the power or logarithm gives proportional symbol laws, and the means agree. The maximum symbol is therefore one, forcing a coherent projector as in \S7. Formula (3) gives (21).

\Needspace{10\baselineskip}\section*{Part II. Gaussian polynomials and nested minors}\label{partII}
\Needspace{6\baselineskip}
\section*{\texorpdfstring{II.1.\enspace The Gaussian comparison}{II.1. The Gaussian comparison}}\label{b13}

Let \(Z\) be an \(n\times m\) matrix of independent standard proper complex Gaussians, \(m\le n\). A scalar standard proper variable has density \(\pi^{-1}e^{-|z|^2}\). For \(1\le j\le m\) write
\[
\Delta_j(Z)=\det Z_{1:j,1:j},\qquad
\xi_j(Z)=Z_1\wedge\cdots\wedge Z_j ,
\]
where \(Z_i\) are columns. Take any integers \(d_j\ge0\), not all zero, and set
\[
\lambda_i=\sum_{j\ge i} d_j\quad(i\le m),\qquad
\lambda_i=0\quad(i>m),\qquad D=\max_j d_j .
\]
Thus \(\lambda\) is any Young diagram with at most \(m\) rows. Suppose \(P\) is a nonzero vector-valued holomorphic polynomial of the form
\[
P(Z)=L\!\left(\bigotimes_{j=1}^m \xi_j(Z)^{\otimes d_j}\right),
\qquad
P_*(Z)=\prod_{j=1}^m \Delta_j(Z)^{d_j},                    \tag{1}
\]
with arbitrary linear \(L\) into a finite-dimensional Hilbert space. The factors in the comparison use \emph{nested minors of one matrix}.

\par\Needspace{6\baselineskip}\place{Gaussian-f25}
\par\Needspace{5\baselineskip}\startresult{Theorem}
Put \(Y=\|P(Z)\|^2,\ B=|P_*(Z)|^2\). For every real \(s>-1/D,\ s\ne0\),
\[
\mathord{\qquad
\frac{Y^s}{\mathbb E Y^s}
\ \le_{\rm cx}\
\frac{B^s}{\mathbb E B^s}.\qquad}                      \tag{2}
\]
Also \(\log Y-\mathbb E\log Y\le_{\rm cx}\log B-\mathbb E\log B\). The inverse endpoint is sharp. Part III gives a sharp small-value comparison for the original polynomials at this endpoint. Equality for a strictly convex test with finite expectations forces \(Y\) to be pointwise a positive multiple of the comparison observable after a fixed unitary change of rows.
\end{statement}

Theorem 4.4 of~\cite{ercan} compares a multilinear map on independent Gaussian inputs to a product of independent scalar Gaussians. The scalar product extremizer lies outside the alternating subspace for wedge degree at least two. Here the benchmark for this subspace is a determinant. Products with repeated columns require the flag structure.

This says which Gaussian flag polynomial captures the most probability in a region of any prescribed Gaussian measure, after normalizing its indicated power to a density. For any event \(S\) of measure \(p\), its mass under the first density is at most the integral of the top \(p\)-fraction of the second density. Choose a top set to attain the bound. This follows by minimizing \(pt+\mathbb E(X-t)_+\) over \(t\) for each normalized \(X\). No assumption of convexity or invariance on the measured region is needed.

For one column the benchmark is the familiar power of one complex Gaussian. For a single nonzero \(d_j\) it is a power of a square Gaussian determinant. Already the diagram \((2,1)\) compares every linear combination of the cubic features
\(Z_{i1}(Z_{k1}Z_{\ell2}-Z_{k2}Z_{\ell1})\)
to \(Z_{11}\Delta_2\), at all convex tests and all powers \(s>-1\). For diagrams of arbitrarily large total degree with all \(d_j\in\{0,1\}\), the inverse range still extends all the way to \(-1\).

This is a result about Gaussian flags with a common ordered column structure. A general polynomial of the same total degree need not have that structure. A separate lemma below does apply to arbitrary, even inhomogeneous, holomorphic polynomials.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{II.2.\enspace Weighted homogenization and stochastic order}{II.2. Weighted homogenization and stochastic order}}\label{b14}

Let \(z\) have independent standard proper complex Gaussian entries. For a finite vector of polynomials \(F(z)=\sum_\nu F_\nu z^\nu\) and any nonnegative integral weights \(w_i\), let
\[
h=\max_{F_\nu\ne0}\langle w,\nu\rangle .
\]
Then the following family is \emph{stochastically nondecreasing} in \(t\in\mathbb R\):
\[
\mathord{\displaystyle
e^{t h}\big\|F((e^{-t w_i/2} z_i)_i)\big\|^2 .}          \tag{3}
\]
This holds for every upper threshold, for arbitrary complex coefficients.

\par\noindent\textit{Proof.}\enspace 
Introduce one scalar \(\tau\) and the holomorphic vector
\[
\widetilde F(z,\tau)
=\sum_\nu F_\nu z^\nu\,\tau^{h-\langle w,\nu\rangle}.
\]
For \(c>0\) the domain \(\{\|\widetilde F\|^2<c\}\) is pseudoconvex, and invariant under \((z_i,\tau)\mapsto(e^{iw_i\theta}z_i,e^{i\theta}\tau)\). Except for the immediate case \(h=0\), contraction by the corresponding nonnegative weights sends every point into the zero-weight coordinate space, which is contained in the domain. A holomorphic function there has no negative circle modes. For each point substitute \((\zeta^{w_i}z_i,\zeta\tau)\) in that function, obtaining a holomorphic function of the disc variable, continuous on the closed disc.

Use the strictly plurisubharmonic weight
\(\phi=\|z\|^2+\phi_k(|\tau|^2)\) with \(\phi_k(x)=x^k+x/k,\ k\ge2\). On this domain the minimal solution of \(\bar\partial f=\bar\partial(\partial_\tau\phi)\) is \(\partial_\tau\phi\), by its circle mode \(-1\). The weighted Hörmander estimate, Theorem 6.3~\cite{ref4} gives
\[
\int |\partial_\tau\phi|^2e^{-\phi}
\le\int \phi_{\tau\bar\tau}e^{-\phi}.
\]
The integrals are over the domain. The estimate is applicable since the squared dual Levi norm of the data equals \(\phi_{\tau\bar\tau}\) and the weighted integrals are finite.

Write \(g_k(x)=\phi_k'(x)e^{-\phi_k(x)}\). The derivative of the pushed density under \(\tau\mapsto e^{t/2}\tau\), from the product density proportional to \(e^{-\|z\|^2}g_k(|\tau|^2)\), equals \(\partial_\tau\bar\partial_\tau e^{-\phi}\) up to the common normalizer. The estimate gives the required nonpositive sign on sublevels. Replace \(\widetilde F(z,\tau)\) by \(\widetilde F(z,e^{t/2}\tau)\) to apply this at any time. The squared radius density \(g_k\) converges weakly to unit mass at 1, by its survival function \(e^{-\phi_k(x)}\). The remaining uniform phase is absorbed in the Gaussian coordinates by the weighted circle symmetry. Pass to bounded continuous increasing tests to obtain (3). For nonnegative real weights use rational approximation and time rescaling. Unitary changes of the Gaussian coordinates are allowed before assigning weights.

The auxiliary coordinate alone has been forced onto a circle. The other coordinates retain their Gaussian density throughout. This permits the weighted sign without claiming a corresponding theorem for arbitrary Haar unitary inputs.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{II.3.\enspace The full matrix response at a level}{II.3. The full matrix response at a level}}\label{b15}

Let \(A\in GL(n,\mathbb C)\), \(Y_A=\|P(AZ)\|^2\), and denote by \(D_H\) differentiation at \(Ae^{tH/2}\) for Hermitian \(H\). Use the trace inner product and write \(W=\nabla\log Y_A\) where the polynomial does not vanish. For any nonnegative smooth \(b\) compactly supported in \((0,\infty)\), the matrix
\[
K_b=\mathbb E[b(Y_A)W]/\mathbb E b(Y_A)
\]
when defined has eigenvalues majorized by \(\lambda\). Indeed, for any rank \(r\) projection \(H\), rotate coordinates to diagonalize it. A wedge of size \(j\) uses at most \(\min(r,j)\) selected rows in any minor in the rotated basis. Thus the degree cap in those rows is
\[
h_r=\sum_j d_j\min(r,j)=\sum_{i=1}^r\lambda_i .
\]
Apply (3) with weight one on the selected rows and zero elsewhere (the cap may be increased). Differentiate an increasing scalar test with derivative \(b(x)/x\). Derivatives are integrable by compact support away from zero and Gaussian polynomial bounds. This gives
\(\operatorname{tr}(H K_b)\le h_r\). The full trace equals \(\sum_i\lambda_i\) by total homogeneity. Diagonalize \(K_b\) and choose its leading eigenspaces to get the assertion. In particular
\[
\|K_b\|_{\rm HS}\le\|\lambda\|_2 .             \tag{4}
\]
Equivalently, the conditional mean response at every level in the almost-everywhere sense lies in the convex hull of unitary conjugates of \(\operatorname{diag}\lambda\). The bound concerns a conditional average. The individual logarithmic derivatives can be arbitrarily large near zeros.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{II.4.\enspace The benchmark and the common differential equation}{II.4. The benchmark and the common differential equation}}\label{b16}

In the thin QR decomposition \(Z=UT\), the frame \(U\) is Haar and independent of \(T\), by left invariance. The variables \(X_i=|T_{ii}|^2\) are independent unit-rate Gammas of shapes \(n-i+1\), by projecting each successive column perpendicular to the previous ones. Thus
\[
Y_A=\|P(AU)\|^2\prod_{i=1}^m X_i^{\lambda_i}.             \tag{5}
\]
In particular, using the joint flag law in Part I, \S1,
\[
\mathbb E B^s=
\prod_{i=1}^m\frac{\Gamma(n-i+1+s\lambda_i)}{\Gamma(n-i+1)}
\prod_{1\le i<j\le n}
\frac{j-i}{j-i+s(\lambda_i-\lambda_j)} .             \tag{6}
\]
For completeness, the nonnegative integer moments of the angular part are the reciprocal dimensions of the highest representations with weights \(k\lambda\). This follows by taking tensor powers of the unit highest vector in (1), using that its orbit spans the irreducible highest summand, and averaging the squared overlap there. The Weyl dimension formula~\cite{ref1} gives the second product for integer \(s=k\). The angular variable is therefore distributed as \(\exp(-\sum_{i<j}(\lambda_i-\lambda_j)E_{ij}/(j-i))\), with independent mean-one exponential \(E_{ij}\), by compact moment determinacy. This proves the full moment formula. The differences satisfy \((\lambda_i-\lambda_j)/(j-i)\le D\) and \(\lambda_i/(n-i+1)\le D\). If a maximizing \(d_i=D\) occurs at \(i<n\), use the pair \(i,i+1\) for divergence at the endpoint. If it occurs only at \(i=n\), the shape-one Gamma is responsible. This includes the scalar case.

Put \(c=\sum_i\lambda_i^2,\ b_0=\sum_i(n+1-2i)\lambda_i\), and \(\mathcal L=\sum D_H^2\) for an orthonormal Hermitian basis. With \(u=\log Y_A\), the differential equation is
\[
\mathcal L\mathbb E\varphi(u)
=c\mathbb E\varphi''(u)+b_0\mathbb E\varphi'(u).
\tag{7}
\]
Only integrable tests with locally justified differentiations will be used. Here is the computation. Complete \(U\) to a Haar flag. Right multiplication of \(A\) by \(g\) changes the input flag by \(g\) and contributes the logarithmic shift
\(\sum_j d_j\log\|\wedge^j g\,\xi_j(U)\|^2\) by triangular factorization. For an exponential test with parameter \(p\), the shift gives the multiplier \(\prod_j a_j(g,U)^{p d_j}\) where \(a_j(g,U)=\|\wedge^j g\,\xi_j(U)\|^2\). After change of flag, the summed second derivative of the weighted pushforward measure at the identity is a smooth invariant density and thus a constant. Test on one to determine it. The first log derivatives for rank \(j\) are \(\operatorname{tr}(P_j H)\), with mutual inner products \(\min(j,k)\) since the planes are nested. The summed second log derivatives are \(j(n-j)\), by expanding the compressed log determinant. Consequently the constant is
\[
p^2\sum_{j,k}\min(j,k)d_jd_k+p\sum_j j(n-j)d_j
=p^2 c+p b_0 .
\]
The same coefficients apply to \(\varphi''\) and \(\varphi'\) by the chain rule, since the differentiated change of variables uses only the first two derivatives and the constant test has zero derivative. The radial factors in (5) stay fixed. This proves (7).

\Needspace{6\baselineskip}
\section*{\texorpdfstring{II.5.\enspace Extremization over polynomials}{II.5. Extremization over polynomials}}\label{b17}\label{Gaussian-f122}

Fix the output dimension and maximize over (1) subject to \(\mathbb E Y=1\). This is a compact sphere in a finite-dimensional space of polynomial maps, identifying linear maps \(L\) giving the same polynomial. First take \(s=1\), and later the other allowed powers. Put \(M=\mathbb E Y_A^s,\ Z_s=Y_A^s/M,\ K=\nabla\log M/s\). By (4) and passage to smooth cutoffs, \(K\) also lies in the indicated convex hull. Here are details that avoid an implicit integrability assumption on the raw log gradient.

Use nonnegative compactly supported smooth cutoffs \(\chi_k(u)\) tending to one, bounded by one. For \(s>0\) take the primitive of \(s e^{su}\chi_k(u)\) starting at \(-\infty\), and for \(s<0\) take the primitive vanishing at \(+\infty\). Each primitive is nonnegative, bounded by \(e^{su}\) and tends pointwise to it. The first derivative of the averaged primitive equals \(s\,\mathbb E[Y_A^s\chi_k(u)W]\). After the flag change of variables of \S4 the derivative acts only on a bounded smooth shift and Jacobian. Dominated convergence therefore gives the desired gradient bound when \(M\) is finite, using \(b(y)=y^s\chi_k(\log y)\) in (4). This reasoning works locally at any \(A\). The flag change shows that finiteness at one \(A\) implies it at all.

Choose a smooth convex test \(\Phi\) with bounded slope and curvature compactly supported in \((0,\infty)\), positive at 1. For \(F(A)=\mathbb E\Phi(Z_s)\), (7) yields
\[
\begin{aligned}
(\mathcal L+2\langle\nabla\log M,\nabla\rangle) F
&= s^2\mathbb E\left[\Phi''(Z_s)Z_s^2
(c+\|K\|^2-2\langle W,K\rangle)\right]\\
&\ge s^2(\sqrt c-\|K\|)^2\mathbb E[\Phi''(Z_s)Z_s^2].       
\end{aligned}\tag{8}
\]
For the first line, the frozen-denominator term in \(Z_s\Phi'\) has coefficient \(s^2c+sb_0\), canceling the contribution of \(\mathcal L M/M\). Moving the remaining \(\Phi'\) cross term to the left gives the drift, and the differentiated argument of \(\Phi'\) gives the two inner-product terms. All derivatives through order two after change of flag are bounded locally by a constant times \(1+Y_A^s\). The raw gradient in the mixed term is used only with a smooth weight supported away from zero and infinity in \(Y_A\). Apply (4) to that weight.

For \(s=1\) continuity of the maximized functional on the polynomial sphere follows by Gaussian domination. At a maximizing polynomial every transformed polynomial still belongs to the same family, and scalar normalization cancels out of \(F\). Thus the left side of (8) is nonpositive at \(I\). The expectation on the right is strictly positive by homogeneity, nonvanishing somewhere, and Gaussian full support. Therefore \(K\) is a unitary conjugate of \(\operatorname{diag}\lambda\), since the squared norm is strictly convex and reaches \(c\) on the orbit.

Rotate the rows accordingly. Choose a diagonal \(H\) with strictly decreasing entries \(h_i\). Then
\[
f(t)=s^{-1}\log\mathbb E\|P(e^{tH/2}Z)\|^{2s}
\quad\text{has}\quad f'(0)=\langle h,\lambda\rangle .      \tag{9}
\]
At \(s=1\) this derivative is an average of the row weights \(\langle h,\nu\rangle\) of the polynomial, since the distinct row multidegrees \(\nu\) are orthogonal by phase invariance. Each is at most \(\langle h,\lambda\rangle\) by the degree caps and summation by parts. Equality requires every surviving monomial to have multidegree \(\lambda\). Expanding each wedge in coordinate minors, saturation of all the caps forces every size \(j\) minor to use precisely rows \(1,\ldots,j\). Hence the polynomial is \(P_*\) times a fixed output vector. This proves the \(s=1\) comparison by approximating stop-loss functions and adding an arbitrarily small admissible curvature at 1 when necessary.

For \(-1/D<s<0\), applying this first comparison to \((y+\delta)^s\) and letting \(\delta\downarrow0\) bounds the negative moments on the entire normalized sphere by (6), after normalizing the benchmark to mean one. A slightly stronger negative moment gives uniform integrability. Thus the functional for all stated \(s\) is continuous on the sphere, also for positive \(s\) by polynomial domination. Equation (8) applies again and gives (9).

There is a shortcut back to first powers. Write \(\eta(y)\) for the conditional mean of the log gradient at \(Y_A=y\), defined on positive compact levels and bounded by (4). The cutoff argument just given identifies
\[
K_s=\frac{\mathbb E[Y_A^s\eta(Y_A)]}{\mathbb E Y_A^s}.
\]
All of these averaging laws are equivalent since \(Y_A>0\) almost surely. If one average has norm \(\sqrt c\), the variance identity and \(\|\eta\|\le\sqrt c\) force \(\eta\) to equal this same matrix almost everywhere. In particular \(K_1=K_s\). The first-power row multidegree argument applies verbatim at that maximizing polynomial. This proves (2) in full. Subtracting 1 and dividing by \(s\) as \(s\downarrow0\) gives the log comparison, using a finite negative moment.

Equality for a strictly convex finite test implies equality of laws by integrating the differences of the stop-loss functions against the curvature measure. Equality of any of the indicated normalized power laws, or of the centered log laws, gives equality of the normalized first-power laws. The maximizing argument at \(s=1\) identifies the polynomial as above. The only analytic estimate imported for this Gaussian proof is the weighted \(\bar\partial\) estimate in \S2.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{II.6.\enspace Extension to arbitrary real weights and nonlinear flag observables}{II.6. Extension to arbitrary real weights and nonlinear flag observables}}\label{b18}

The same comparison holds for \(d_j\ge0\) real, not all zero. Use a nonzero continuous \(f\ge0\) on the complete flag with
\[
\partial\bar\partial\log f+\sum_{j<n} d_j\theta_j\ge0
\]
in the notation of Part I, \S1. Take a square Gaussian matrix and its initial flag \(x(Z)\), and put
\[
Y(Z)=f(x(Z))\prod_{j=1}^n\|\xi_j(Z)\|^{2d_j},
\qquad B(Z)=\prod_{j=1}^n |\Delta_j(Z)|^{2d_j}.
\]
Then (2) and its centered log version hold as stated. We assert the rigidity result of \S1 for the polynomial case.

Here are the details needed beyond the polynomial proof. Start with smooth positive \(f\). For a rank \(r\) row projection \(H\), with \(h_r=\sum_i\lambda_i{\bf1}_{i\le r}\), consider off the exceptional set
\[
\mathcal Y(Z,\tau)=|\tau|^{2h_r}Y(A\tau^{-H}Z),
\qquad \tau^{-H}=I-H+\tau^{-1}H.
\]
Its logarithm is plurisubharmonic by the curvature hypothesis and holomorphic pullback. It is locally bounded above near \(\tau\det Z=0\) since \(f\) is bounded and
\(\tau^{\min(r,j)}\wedge^j(A\tau^{-H})\)
is polynomial in \(\tau\) by the rank bound. Extend the logarithm plurisubharmonically across this hypersurface by upper limits, using the removable singularity theorem for locally upper bounded plurisubharmonic functions. Under simultaneous scaling of the selected rows and \(\tau\) by \(\zeta\), \(\mathcal Y\) scales by \(|\zeta|^{2h_r}\), also for the extension by upper limits. Its value is zero at the fixed locus, directly by the local wedge bounds. Thus the weighted-circle proof of \S2 applies on every positive sublevel, and gives (4). For clarity about pseudoconvexity here, the lifted function is continuous wherever the weighted wedges for all active indices are nonzero. The flag function descends to those indices because on compact connected fibers of the partial-flag projection \(\log f\) is plurisubharmonic and hence constant. The weighted wedges have a well-defined nested limit there by continuity of the incidence equations. At a zero of any active weighted wedge the factor tends to zero. Equivalently these continuous extensions of \(\mathcal Y\) give pseudoconvex sublevels directly.

For the differentiation in (4), at each fixed \(A\) the right perturbation acts by a bounded smooth change on the compact flag and a smooth bounded logarithmic shift, as in (7), with the radial variables unchanged. All logarithmic derivatives are bounded for such fixed data. Equation (8) therefore holds. Use the maximum principle of Part I, \S4 on \(SL(n,\mathbb C)\) with \(m=M\), \(\beta=s\sum_{j<n}d_j\omega_j\). The scalar direction in (8) has zero first and second derivatives on \(F\), so deleting it from the operator changes nothing. The bound on \(\nabla\log M\) follows from (4). Formula (5) with \(f\) in place of the squared polynomial gives precisely the same independent radial factors for \(Y\) and \(B\). The flag part of \(M\) is comparable to \(D_\beta\) there. At simultaneous separation of all singular values the unit-flag factor approaches the value of \(f\) at the leading flag times the angular benchmark after removal of the deterministic scale, as in that proof's (14)--(15). The independent Gamma factors stay in the limit. The slightly stronger moment needed for uniform integrability exists by (6). The maximum principle therefore gives the right side of (2). If only \(d_n>0\), \(f\) is constant and the assertion is immediate.

Finally approximate continuous \(f\) by compact unitary convolution plus a small positive constant, as in Part I, \S7. Pass at \(s=1\) first, then use the negative moment argument of \S5 and Gaussian domination for the other exponents. This finishes the nonlinear comparison.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{II.7.\enspace Joint laws for different diagrams}{II.7. Joint laws for different diagrams}}\label{b19}

The same matrix can be used to measure unrelated diagrams, padding with unused Gaussian columns to make a common square matrix. For one observation \(Y_i\) per diagram \(\lambda^{(i)}\), let \(\beta_i=p_i\lambda^{(i)}\) and \(\beta=\sum\beta_i\). Write
\[
C_G(\beta)=
\prod_{j=1}^n\frac{\Gamma(n-j+1+\beta_j)}{\Gamma(n-j+1)}
\prod_{j<k}\frac{k-j}{k-j+\beta_j-\beta_k}.
\]
Require that each \(\beta_i\) and \(\beta\) have adjacent differences greater than \(-1\), including the last coordinate with the next taken as zero. If all powers have the same sign,
\[
\frac{\mathbb E\prod_iY_i(Z)^{p_i}}{\prod_i\mathbb E Y_i(Z)^{p_i}}
\le \frac{C_G(\beta)}{\prod_i C_G(\beta_i)} .
\]
For two powers of opposite sign the comparison reverses. This follows by applying Part I, Theorem 1 on the angular flag, and integrating the \emph{same} independent QR radii in the numerator, with separate copies in the denominator. Simultaneously aligned nested minors attain the constants. The first-power convex-order assertion of \S1 is stronger for a single normalization and has its own proof.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{II.8.\enspace A consequence for general polynomials}{II.8. A consequence for general polynomials}}\label{b20}

\par\Needspace{6\baselineskip}\place{Gaussian-f202}
The coordinate phenomenon of \S2 has an intrinsic formulation. For an arbitrary homogeneous vector polynomial \(F(z)=\sum_\nu F_\nu z^\nu\), let \(\mathcal N\) be the convex hull of its nonzero exponent vectors. Let \(D_i\) denote the derivative under \(z_i\mapsto e^{t/2}z_i\) at zero. Then
\[
\mathbb E\!\left[(D_i\log\|F(z)\|^2)_i
\ \middle|\ \|F(z)\|^2=y\right]\in\mathcal N
\quad\text{for almost every positive level }y .
\]
\par\Needspace{6\baselineskip}\place{Gaussian-f208}
Indeed \S2 gives the support-function inequality in every nonnegative direction, first integrated against smooth nonnegative weights on positive compact levels. Total homogeneity fixes the sum of coordinates, so adding a common constant to all components of any real direction reduces to that case. Take a countable dense family of directions. No highest-weight condition is used for this conclusion.

Consequently, for any real \(w\) and \(t>0\), the random variable \(\|F((e^{tw_i/2}z_i)_i)\|^2\) is stochastically between the two scalar multiples of \(\|F(z)\|^2\) with factors
\[
\exp(t\min_{\nu\in\mathcal N}w\cdot\nu),\qquad
\exp(t\max_{\nu\in\mathcal N}w\cdot\nu).
\]
Apply \S2 to \(w\) and \(-w\) after a common scalar shift. The inclusion is a statement about derivatives averaged at each level. Destructive interference prevents replacing it by a polynomial identity at every point.

\Needspace{10\baselineskip}\section*{Part III. Sharp probabilities of small values}\label{partIII}
\Needspace{6\baselineskip}
\section*{\texorpdfstring{III.1.\enspace An extremum for the original measurement}{III.1. An extremum for the original measurement}}\label{b22}

Let \(K\) be any compact connected semisimple group, \(\lambda=\sum_j d_j\omega_j\ne0\) a dominant integral highest weight, \(\sigma\) any density matrix in \(V_\lambda\). For the invariantly distributed flag \(x\), put
\[
Y=Q_\sigma(x)=\langle v_\lambda(x),\sigma v_\lambda(x)\rangle,
\qquad B=|\langle v_\lambda,v_\lambda(x)\rangle|^2.
\]
The latter is the symbol of a coherent projector. The means are both \(1/\dim V_\lambda\). This part concerns the probability under Haar measure that the symbol itself is near zero. There is no additional radius in the statements about these measurements.

Set
\[
D=\max d_j,\quad \nu=1/D,\quad
m=\#\{\alpha>0: c_\alpha(\lambda)=D\},\qquad
c_\alpha(\lambda)=
\frac{\langle\lambda,\alpha^\vee\rangle}
{\langle\rho,\alpha^\vee\rangle}.
\]
Here \(\rho\) is the half sum of positive roots. Equivalently \(m\) counts the positive roots supported on nodes at which the highest-weight coefficient is maximal. Write
\[
\delta(Y)=\mathbb E\log Y-\mathbb E\log B .
\]

\par\Needspace{6\baselineskip}\place{Sharp27}
\par\Needspace{5\baselineskip}\startresult{Theorem}
The coherent state has the largest leading small-value law among all fixed states. More precisely,
\[
\mathord{\displaystyle
\lim_{t\downarrow0}
\frac{\Pr\{Y\le t\}}{\Pr\{B\le t\}}
\ \le\ \exp(-\delta(Y)/D)\ \le\ 1 .}                    \tag{1}
\]
The limit exists. For every noncoherent state the second inequality is strict. Thus for each fixed noncoherent state the pointwise small-value probability is strictly smaller for all sufficiently small \(t>0\). Coherent projectors attain equality. The benchmark is explicit,
\[
\Pr\{B\le t\}\sim
\frac{D^{1-m}}{(m-1)!}
\prod_{\alpha:\,c_\alpha(\lambda)<D}
(1-c_\alpha(\lambda)/D)^{-1}
t^{1/D}(\log(1/t))^{m-1}.                           \tag{2}
\]
Uniformly over states, including those chosen as a function of \(t\),
\[
\Pr\{Y\le t\}\ \le\
C_\lambda\,t^{1/D}(1+|\log t|)^{m-1}\quad(0<t<1).        \tag{3}
\]
Both the power and the logarithmic correction in this uniform bound are optimal. The assertion with optimal leading coefficient (1) takes the state fixed before passing to the limit. It does not interchange a supremum and a limit.
\end{statement}

For example the weight \(\rho\) on any such group has \(D=1\) and \(m\) equal to the number of positive roots. The benchmark CDF is
\[
t\sum_{j=0}^{m-1}\frac{(\log(1/t))^j}{j!},
\qquad 0<t\le1 .
\]
Already on \(SU(3)\) this has a squared logarithm. For a single fundamental weight in type A, \(m=1\). The powers alone would miss this distinction for general weights.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{III.2.\enspace Why the constant is determined}{III.2. Why the constant is determined}}\label{b23}\label{Sharp56}

Use Theorems 2 and 3 of Part I. By its joint exponential representation, \(-\log B\) is \(D\) times a sum of \(m\) independent mean-one exponentials plus an independent nonnegative variable with an exponential moment strictly beyond \(1/D\). Integrating the Gamma tail over that variable proves (2), including the product of exponential moments in its coefficient.

The power-mean comparison between zero and one gives \(\delta(Y)\ge0\), with equality precisely at coherent projectors by the rigidity proof there. Comparing \(-b\) and zero for \(0<b<\nu\) gives the stronger estimate
\[
\frac{\mathbb E Y^{-b}}{\mathbb E B^{-b}}
\le e^{-b\delta(Y)} .               \tag{4}
\]
This is where comparison across \emph{different normalizations} is important. By itself the existence of all the moments in (4) would not determine the logarithmic power or the leading constant.

For a fixed state having zeros, \S3 below gives
\[
\Pr(Y\le t)\sim A t^\gamma(\log(1/t))^{l-1},
\quad A>0,\ \gamma>0,\ l\ge1.            \tag{5}
\]
A positive minimum gives ratio zero directly. For (5), integration by parts gives
\[
\mathbb E Y^{-b}\sim
\gamma A(l-1)!\,(\gamma-b)^{-l}
\qquad (b\uparrow\gamma).
\]
Indeed the singular term is \(b\int_0^{t_0} t^{-b-1}\Pr(Y\le t)\,dt\). Thus (4) implies \(\gamma\ge\nu\), and if equal then \(l\le m\). The small-value ratio tends to zero unless both match. In the matching case the ratio of the two diverging negative moments tends to precisely the ratio of leading CDF coefficients. Now (4) proves (1).

For (3), choose \(a=2/D>\nu\) and \(R\sim{\rm Beta}(a,1)\) independent. Theorem 3 of the same proof at \(s=1\) gives \(RY\le_{\rm cx}RB\). Since \(R\le1\),
\[
t\Pr(Y\le t)
\le \mathbb E(2t-RY)_+
\le \mathbb E(2t-RB)_+
\le 2t\Pr(RB\le2t).
\]
The extra log variable \(-\log R\) is exponential of rate \(a>\nu\), so the last CDF has the same power and logarithmic order as (2). This proves the uniform assertion without needing uniformity of resolution of singularities. In particular a direct Markov bound optimized over (4), which loses one logarithmic factor, is unnecessary.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{III.3.\enspace The geometric input at the zero set}{III.3. The geometric input at the zero set}}\label{b24}

We give details of (5) to specify precisely the imported geometry. The projective highest-line map from the complex flag is holomorphic algebraic. In a local holomorphic lift of that line the symbol is the sum of squared moduli of the components of the lift after applying \(\sigma^{1/2}\), divided by the squared norm of the lift. The denominator is smooth and positive. Apply the classical log resolution theorem to the ideal of these components, which is independent of local trivializations. The resolution and local Jacobian description used here are those in Musta\c{t}\u{a}, \S1.1, Theorems 1.1--1.2 and their proof~\cite{ref5}. For a real analytic account of the corresponding sublevel asymptotic see also Lin, Uhler, Sturmfels and Bühlmann, \S3~\cite{ref6}.

On a compact resolved chart, split into smaller polydiscs as needed. The function and the pullback of volume, up to a nonnegative smooth partition of unity factor in the volume, take the form
\[
U(z)\prod_{i=1}^k |z_i|^{2a_i},
\qquad V(z)\prod_{i=1}^k |z_i|^{2b_i}\,d{\rm vol}(z).
\]
The unit \(U\) is smooth positive, bounded away from zero and infinity. The factor \(V\) is smooth bounded and nonnegative, positive wherever the partition factor is positive. Retain \(a_i>0\) and absorb any remaining volume factors in the other variables. The exceptional set itself has measure zero. The Haar measure on the compact flag is smooth positive, so the only vanishing powers in its pullback arise from the Jacobian. The resolution can be taken to be an isomorphism off the zero set.

For clarity, let \(\gamma\) be the smallest \((b_i+1)/a_i\) on the resolution and \(l\) the largest number of minimizing divisors meeting at one point. With rescaled unit coordinate discs, set \(y_i=-a_i\log |z_i|^2\). Each volume factor becomes a constant times \(e^{-(b_i+1)y_i/a_i}\,dy_i\,d\theta_i\). Set \(L=\log(1/t)\). Locally the desired event is
\[
\sum_i y_i\ge L+\log U(z).
\]
In a chart with \(l\) critical variables let \(s\) be their sum and parametrize their relative proportions by the unit simplex. Their joint radial factor is \(e^{-\gamma s}s^{l-1}ds\) times simplex measure. Put \(s=L+v\). After division by \(e^{-\gamma L} L^{l-1}\), all critical coordinates tend to zero for fixed \(v\) and interior simplex proportions. The threshold becomes \(v\ge\log U(0,z')-\sum' y_i\), with primes indicating the other variables. Dominated convergence applies. In fact \(v\ge -C-\sum' y_i\) on the event, the polynomial factor is bounded by \((1+v_+)^{l-1}\) for \(L\ge1\), and the noncritical exponential rates exceed \(\gamma\). Thus the limit is finite, and positive on a chart whose partition factor is positive at a point of maximal intersection. The same estimate with fewer critical variables gives lower logarithmic order. A chart with no critical variables has strictly better exponential decay by a slightly stronger exponential moment. These local estimates give (5). In particular \(\gamma\) is the log canonical threshold of the ideal of components.

\smallheading{What the older threshold theorem covers.}
Smirnov, Theorem 3.2 and Remark 3.4~\cite{ref7}, following Pasquier and using Hwang's product theorem, gives the divisor threshold bound \(1/\max d_j\). The same lower bound for an ideal of several components follows by using any one nonzero component. We use that as a point of comparison. Formula (1) addresses the leading probability including its coefficient, and (3) keeps the logarithmic power uniformly over states.

It follows in geometric language that every such system of sections has log canonical threshold at least \(1/D\) at its zeros. At the extremal threshold at most \(m\) minimizing divisors meet on a log resolution. The coherent system realizes both extrema, and (1) compares the leading volumes even when these two discrete invariants coincide.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{III.4.\enspace Gaussian matrices}{III.4. Gaussian matrices}}\label{b25}

There is a version of (1)--(3) for the Gaussian polynomial theorem of Part II. Use its \(Y,B\), each divided by its own mean. Write \(\lambda_i=\sum_{j\ge i} d_j\), \(D=\max d_j\), and \(d_j=0\) beyond the column count. Keep \(\nu=1/D\), and put
\[
m=\#\{i<j\le n:\lambda_i-\lambda_j=D(j-i)\}
+\#\{i\le n:\lambda_i=D(n-i+1)\}.
\]
Equivalently this counts the subintervals of the word \(d_1,\ldots,d_n\) all of whose entries equal \(D\), including intervals ending at \(n\). If \(M_B(p)=\mathbb E B^p\) denotes the \emph{normalized} moment from (6) of Part II, the benchmark leading coefficient is
\[
\frac{\lim_{b\uparrow\nu}(\nu-b)^m M_B(-b)}
{\nu(m-1)!}.
\]
The power and logarithmic form is \(t^\nu(\log(1/t))^{m-1}\). For example taking every size once in a square \(n\times n\) matrix gives power one and logarithmic exponent \(n(n+1)/2-1\).

To verify this assertion, the Gaussian convex order at first powers gives \(\delta(Y)\ge0\) by the logarithm, strictly for every polynomial outside the equality family. Applying the logarithm to the comparison of \emph{normalized negative powers} gives (4). For the fixed-polynomial volume asymptotic first take the unit direction of the entire Gaussian input vector in \(\mathbb C^{N}\) with \(N=n\) times the column count. The angular squared norm is a symbol on \(\mathbb{CP}^{N-1}\), up to a constant, by total homogeneity of the polynomial. Thus \S3 applies if it has zeros. Multiply by an independent \(X^k\) where \(X\sim{\rm Gamma}(N,1)\) and \(k=\sum_i\lambda_i\) is the total degree. This factor has small-value exponent \(N/k\) and no logarithm.

For two independent factors of this form, the smaller exponent survives, with the same logarithmic power, when the exponents differ. This follows by conditioning on the factor with larger exponent and using a slightly stronger negative moment for domination. The same holds when one factor is bounded away from zero. When both exponents equal \(\gamma\), the Gamma-power factor has density \(c x^{\gamma-1}(1+o(1))\) at zero with \(c>0\). In the product CDF integral over \(t/\epsilon<x<\epsilon\) the leading term is proportional to
\[
t^\gamma\int_{t/\epsilon}^{\epsilon}
(\log(x/t))^{l-1}\frac{dx}{x}
\sim t^\gamma(\log(1/t))^l/l .
\]
Use \(\epsilon\) small to make both asymptotic errors uniformly small on that interval. The two excluded pieces are of lower order by the Gamma CDF at zero and its rapid decay at infinity. This proves the required power-log form for each fixed polynomial. The benchmark moment formula has precisely \(m\) factors with a simple pole at the first singularity, giving the stated leading coefficient. Apply (4) as before to obtain (1). For the uniform estimate (3) the first-power Gaussian convex order gives the same positive-part proof with \(R=1\).

These endpoint conclusions apply to the original polynomial and quantum inputs. The log-resolution argument uses analyticity of local defining sections. The broader continuous curvature class of Part I has not been assumed to have an analytic sublevel expansion.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{III.5.\enspace Two examples at the inverse endpoint}{III.5. Two examples at the inverse endpoint}}\label{b26}

Let \(\psi=(e_1\wedge e_2+e_3\wedge e_4)/\sqrt2\) in \(\bigwedge^2\mathbb C^4\). Its contraction with the first column of a uniform frame has norm \(1/\sqrt2\) and lies in the orthogonal complement. Conditional on that column the paired symbol therefore has law \(\frac12{\rm Beta}(1,2)\). The coherent overlap has law \({\rm Beta}(1,2){\rm Beta}(2,2)\) with independent factors by the Weyl product. The two densities at zero are 4 and 6. Both have exponent one and no logarithmic correction. The ratio in (1) is \(2/3\). Differentiation of their Mellin transforms gives \(\delta=5/6-\log2\), so \(2/3<2e^{-5/6}<1\). This distinguishes measurements even when both discrete singularity invariants agree.

For a three-by-three complex Gaussian matrix the polynomial \(\Delta_1\Delta_2\) has mean squared modulus 3. Its mean-normalized squared modulus has leading CDF \(\frac34 t(\log(1/t))^2\). Indeed the angular negative moment contributes \((1-b)^{-3}\) and the radial part tends to \(1/2\). On multiplying the polynomial by \(\Delta_3\) the mean squared modulus becomes 45. The angular law stays the same. The radial negative moment now contributes a further pole of order three with leading coefficient \(1/12\). The resulting normalized CDF is asymptotic to \(\frac1{32}t(\log(1/t))^5\). In particular the square terminal determinant cannot be discarded when computing the endpoint law.

\Needspace{25\baselineskip}
\section*{Open question}\label{question}
\noindent\textit{For each fixed highest weight, does \(\lim_{t\downarrow0}\sup_\sigma\Pr\{Q_\sigma\le t\}/\Pr\{B_\lambda\le t\}=1\)?}

The leading coefficient is sharp at each fixed state. The uniform estimate has the correct power and logarithm but leaves a constant. An optimizing sequence could approach a singular coherent orbit at a rate coupled to the threshold, where the fixed-state expansion gives no uniform remainder.
\section*{Acknowledgments}
The author used ChatGPT for mathematical exploration, proof development, literature searches and preparation of the manuscript.

\end{document}